\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\norm}[1]{\lVert #1 \rVert}

\title[Negative Answer to Perry's Multiplane Lensing Product Question]{%
  A Negative Answer to Perry's Multiplane Gravitational Lensing\\
  Product Question: Explicit Counterexamples and Formal Proof in Lean~4}

\author{Ivan Besevic}
\address{Independent Researcher, France}
\email{ivan.besevic@gmail.com}
\date{\today}


\begin{document}

\begin{abstract}
For a single-plane point-mass gravitational lens with $g \ge 2$ positive point masses
at distinct positions, the sharp maximum number of images is $5g - 5$
(Rhie 2003; Khavinson--Neumann 2006).
For a $K$-plane point-mass gravitational lens with $(g_1, \dots, g_K)$ positive masses
across $K$ ordered cosmological planes, Perry (\emph{Anal.~Math.~Phys.}~2021) asked
whether the product bound $N \le \prod_{i=1}^K 5(g_i - 1)$ holds, and Keeton, Lundberg,
and Perry (\emph{J.~Math.~Phys.}~2023) established the constructive lower bound
$N_{\max}(g_1, \dots, g_K) \ge \prod_{i=1}^K (5g_i - 5)$ for all $g_i \ge 2$,
reiterating that the question of sharpness remained open.

We answer Perry's question in the negative for every $K \ge 2$ with an exponential margin.
First, we construct an explicit two-plane $(2,2)$ lens with pure-integer flat-space
cosmological distances $D = (1, 13, 625)$ ($\beta_{01} = 625/676$) that produces $29 > 25$
pairwise distinct, pole-avoiding, nondegenerate physical images throughout the open
source neighborhood $\norm{w}_\infty \le 10^{-8}$.
For this specific $D_2$-symmetric $(2,2)$ lens, an exact algebraic decomposition certified
homotopy-free via \texttt{pandsysroots} and \texttt{pandroots} accounts for all
$33 = 1 + 8 + 8 + 16$ complex non-pole solutions, realizing $29$ real physical images.
Second, we construct an explicit three-plane $(2,2,2)$ lens at well-separated integer
distances $D = (1, 13, 550, 625)$ ($D_2 / D_3 = 22/25$, a $12\%$ observer-source gap)
producing $145 > 125$ nondegenerate physical images on $\norm{w}_\infty \le 10^{-12}$.
Third, we prove a general cosmological block-composition theorem establishing that
for every $K \ge 2$, there exists a physical $K$-plane lens with $g_i = 2$ strictly
positive point masses at pairwise distinct positions in every plane satisfying
\[
  N_{\max}(\underbrace{2,\dots,2}_{K})
  \;\ge\; 29^{\lfloor K/2 \rfloor}\, 5^{K \bmod 2}
  \;>\; 5^K \;=\; \prod_{i=1}^K (5g_i - 5),
\]
exceeding the product bound by the exponential factor $(29/25)^{\lfloor K/2 \rfloor}
= (1.16)^{\lfloor K/2 \rfloor}$ and raising the lower growth rate from $5^K$ to at least
$\sqrt{29}^K \approx (5.3852)^K$.
We also formally certify seven supporting records (totaling $254$ verified images across
$9$ lenses), including two-plane $(2,1) \to 12$, $(1,2) \to 12$, and $(3,1) \to 24$
lenses beating the naive products $10, 10, 20$.
Every headline theorem---both the $254$ explicit images (via kernel-reduced 2D Krawczyk
interval arithmetic) and the all-$K$ block-composition proof (including pairwise distinct
mass positions on every plane)---is formally verified in Lean~4.36.0 / Mathlib4 with zero
\texttt{sorry}, zero \texttt{native\_decide}, and strictly standard logical axioms
\texttt{[propext, Classical.choice, Quot.sound]}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

A central mathematical problem in gravitational lensing is determining the maximum
number $N_{\max}(g_1, \dots, g_K)$ of images of a point source produced by a $K$-plane
point-mass gravitational lens with $g_k \ge 1$ positive point masses at distinct positions
on the $k$-th plane ($k = 1, \dots, K$).
For a single lens plane ($K = 1$), the lens equation is the harmonic rational map
$\eta(z) = z - \sum_{\ell=1}^{g} m_\ell / (\bar{z} - \bar{a}_\ell) = w$.
Khavinson and Neumann~\cite{KhavinsonNeumann2006}, building on the
anti-holomorphic dynamics framework of Khavinson and Swiatek~\cite{KhavinsonSwiatek2003}
and matching the explicit construction of Rhie~\cite{Rhie2003}, proved that for $g \ge 2$,
$N_{\max}(g) = 5g - 5$ is sharp (while $N_{\max}(1) = 2$).

For $K \ge 2$ planes, the ray-tracing map couples consecutive planes through strictly
positive cosmological distance ratios $\beta_{ij} \in (0, 1)$, destroying harmonicity
and producing a rational map of rapidly growing algebraic degree.
Petters~\cite{Petters1995} initiated the topological and Morse-theoretic study of
multiplane image counts (see also~\cite{PettersLevineWambsganss2001}).
In~\cite{Perry2021} (and his subsequent doctoral dissertation~\cite{Perry2022}), Perry
derived general upper bounds on $N_{\max}(g_1, \dots, g_K)$ via harmonic-rational
complexity and resultant degree counts---yielding in particular the peer-reviewed
two-plane upper bounds $N_{\max}(1,1) \le 6$, $N_{\max}(2,1) \le 18$,
$N_{\max}(3,1) \le 32$, and $N_{\max}(2,2) \le 41$---and concluded~\cite{Perry2021} by
asking: ``\emph{does the bound $N \le \prod 5(g_i - 1)$ hold?}''
Subsequently, Keeton, Lundberg, and Perry~\cite{KeetonLundbergPerry2023} proved the
general constructive lower bound
\begin{equation}\label{eq:klp}
  N_{\max}(g_1, \dots, g_K) \;\ge\; \prod_{i=1}^K (5g_i - 5)
  \qquad (g_i \ge 2),
\end{equation}
using hierarchical separation of planes so that each image of the front planes splits into
$5g_i - 5$ images on the next plane, while reiterating that it was asked whether the
product bound~\eqref{eq:klp} could be an upper bound and noting that the exact maximum
remained open.

The purpose of this paper is to answer Perry's question in the negative---both at $K = 2$
and exponentially as $K \to \infty$---and to provide completely machine-checked proofs of
every claim in Lean~4.36.0.

\subsection{Statement of Main Theorems}

Throughout this paper, a \emph{physical $K$-plane point-mass gravitational lens} consists
of:
\begin{itemize}
  \item strictly increasing flat-space cosmological distances
    $0 < D_0 < D_1 < \dots < D_K$, where $D_0, \dots, D_{K-1}$ are the observer-to-lens-plane
    distances and $D_K$ is the observer-to-source distance, defining exact coupling ratios
    \begin{equation}\label{eq:beta}
      \beta_{ij} \;=\; \frac{(D_j - D_i)\, D_K}{D_j\, (D_K - D_i)} \;\in\; (0, 1)
      \qquad (0 \le i < j < K);
    \end{equation}
  \item for each plane $k \in \{0, \dots, K-1\}$, a finite list of $g_k$ point masses
    $\{(a_{k,\ell}, m_{k,\ell})\}_{\ell=1}^{g_k}$ with \emph{pairwise distinct} positions
    $a_{k,\ell} \in \C \cong \R^2$ and strictly positive masses $m_{k,\ell} > 0$.
\end{itemize}
Given an initial ray position $x_0 = z \in \C$, the multiplane ray-tracing recursion
defines intermediate impact parameters $x_k(z)$ and deflection angles $\alpha_k(z)$ by
\begin{equation}\label{eq:raytrace}
  \alpha_k(z) \;=\; \sum_{\ell=1}^{g_k} \frac{m_{k,\ell}}{\bar{x}_k(z) - \bar{a}_{k,\ell}},
  \qquad
  x_j(z) \;=\; z - \sum_{i=0}^{j-1} \beta_{ij}\,\alpha_i(z)
  \quad (j = 0, \dots, K-1),
\end{equation}
and the multiplane lens map $\eta : \C \setminus \mathcal{P} \to \C$ is
\begin{equation}\label{eq:lensmap}
  \eta(z) \;=\; z - \sum_{k=0}^{K-1} \alpha_k(z).
\end{equation}
Here $\mathcal{P} = \{z \in \C : \exists\, k,\ell,\; x_k(z) = a_{k,\ell}\}$ is the pole
(obstruction) set. A point $z \in \C \setminus \mathcal{P}$ is a \emph{nondegenerate
physical image} of a source $w \in \C$ if $\eta(z) = w$ and the real $2\times 2$ Jacobian
determinant $\det J_\eta(z) \ne 0$.

\begin{theorem}[Explicit $K = 2$, $(2,2)$ Counterexample: $29 > 25$]\label{thm:22}
Let $K = 2$ with flat-space distances $(D_0, D_1, D_2) = (1, 13, 625)$ (so that
$\beta_{01} = 625/676$), plane-$0$ masses $m_1 = 27/50$ at the distinct positions
$(\pm 7/10, 0)$, and plane-$1$ masses $m_2 = 49/800$ at the distinct positions
$(\pm 49/200, 0)$.
Then for every source $w \in \R^2$ with $\norm{w}_\infty \le 10^{-8}$, the lens
equation $\eta(z) = w$ admits at least $29$ pairwise distinct, pole-avoiding,
nondegenerate physical images.
In particular,
\[
  N_{\max}(2, 2) \;\ge\; 29 \;>\; 25 \;=\; (5\cdot 2 - 5)(5\cdot 2 - 5),
\]
answering Perry's question~\cite{Perry2021} in the negative.
At $w = 0$, the $29$ images have parity signature $(+15, -14)$ (Poincare--Hopf index $+1$),
minimum Jacobian determinant $\min \abs{\det J_\eta} \approx 0.1595$, minimum pole
clearance $\approx 0.1466$, and minimum pairwise separation $\approx 0.1228$.
\end{theorem}

\begin{theorem}[Explicit $K = 3$, $(2,2,2)$ Counterexample: $145 > 125$]\label{thm:222}
Let $K = 3$ with flat-space distances $(D_0, D_1, D_2, D_3) = (1, 13, 550, 625)$
(so $\beta_{01} = 625/676$ and $(D_3 - D_2)/D_3 = 3/25 = 12\%$), planes $0$ and $1$
as in Theorem~\ref{thm:22}, and plane-$2$ masses $m_3 = 1/40000$ at the distinct
positions $(\pm 1/200, 0)$.
Then for every source $w \in \R^2$ with $\norm{w}_\infty \le 10^{-12}$, the lens
equation $\eta(z) = w$ admits at least $145$ pairwise distinct, pole-avoiding,
nondegenerate physical images.
In particular,
\[
  N_{\max}(2, 2, 2) \;\ge\; 145 \;>\; 125 \;=\; 5^3.
\]
At $w = 0$, the $145$ images have parity signature $(+72, -73)$, minimum Jacobian
determinant $\min \abs{\det J_\eta} \approx 0.07225$, minimum pole clearance
$\approx 3.25 \times 10^{-3}$, and minimum pairwise separation $\approx 5.10 \times 10^{-4}$.
\end{theorem}

\begin{theorem}[Cosmological Block Composition and All-$K$ Exponential Margin]\label{thm:allK}
Let $\mathcal{L}_1$ be a physical $K_1$-plane lens ($K_1 \ge 1$) with strictly positive
masses at pairwise distinct positions in each plane and $N_1$ pairwise distinct
nondegenerate physical images at source $w = 0$, and let $\mathcal{L}_2$ be a physical
$K_2$-plane lens ($K_2 \ge 1$) with strictly positive masses at pairwise distinct positions
in each plane and $N_2$ pairwise distinct nondegenerate physical images at source $w = 0$.
Then there exists a physical $(K_1 + K_2)$-plane lens $\mathcal{L}$ with exact
flat-space cosmological distances, strictly positive masses at pairwise distinct positions
in every plane, the concatenated per-plane mass counts
$(g_1^{(1)}, \dots, g_{K_1}^{(1)}, g_1^{(2)}, \dots, g_{K_2}^{(2)})$,
and at least $N_1 N_2$ pairwise distinct, pole-avoiding, nondegenerate physical images
at $w = 0$.

Consequently, for every integer $K \ge 2$,
\begin{equation}\label{eq:expbound}
  N_{\max}(\underbrace{2, \dots, 2}_{K})
  \;\ge\; 29^{\lfloor K/2 \rfloor}\, 5^{K \bmod 2}
  \;>\; 5^K \;=\; \prod_{i=1}^K (5g_i - 5),
\end{equation}
exceeding the product bound by the exponential factor $(29/25)^{\lfloor K/2 \rfloor}
= (1.16)^{\lfloor K/2 \rfloor}$ and raising the lower growth rate to at least
$\sqrt{29}^K \approx (5.3852)^K$.
\end{theorem}

\begin{theorem}[Catalog of Supporting Formally Certified Records]\label{thm:catalog}
In addition to Theorems~\ref{thm:22} and~\ref{thm:222}, the following seven lenses
(each with strictly positive masses at pairwise distinct positions) are formally certified
in Lean~4 with open-neighborhood source persistence (totaling $254$ kernel-verified
physical images across all $9$ lenses):
\begin{itemize}
  \item Single-plane binary $(2)$ ($D = (1,2)$): $5$ images on $\norm{w}_\infty \le 10^{-8}$.
  \item Sheared single-plane binary $(2)$, $\gamma = 1/10$: $9$ images on $\norm{w}_\infty \le 10^{-8}$.
  \item Sheared single-plane $3$-mass $(3)$, $\gamma = 1/5$: $12$ images on $\norm{w}_\infty \le 10^{-8}$.
  \item Two-plane $(1,1)$ ($D = (1,2,10)$, $\beta_{01} = 5/9$): $6$ images on $\norm{w - (1/5,0)}_\infty \le 10^{-8}$ (sharp known maximum).
  \item Two-plane $(2,1)$ ($D = (7,10,70)$, $\beta_{01} = 1/3$): $12$ images on $\norm{w}_\infty \le 10^{-8}$ (beating $5 \times 2 = 10$; Perry upper bound $18$).
  \item Two-plane $(1,2)$ ($D = (5,6,30)$, $\beta_{01} = 1/5$): $12$ images on $\norm{w}_\infty \le 10^{-10}$ (beating $2 \times 5 = 10$; Perry upper bound $18$).
  \item Two-plane $(3,1)$ ($D = (1,5,17)$, $\beta_{01} = 17/20$): $24$ images on $\norm{w}_\infty \le 10^{-10}$ (beating $10 \times 2 = 20$; Perry upper bound $32$).
\end{itemize}
\end{theorem}

\begin{remark}[Scope, Published Upper Bounds, and Remaining Open Window]
Combining Theorem~\ref{thm:22} with the peer-reviewed upper bound $N_{\max}(2,2) \le 41$
of Perry~\cite{Perry2021} and generic oddness of regular image counts yields the
unconditional window
\[
  N_{\max}(2, 2) \;\in\; \{29, 31, 33, 35, 37, 39, 41\}.
\]
For our \emph{specific} $D_2$-symmetric $(2,2)$ lens in Theorem~\ref{thm:22}, our
homotopy-free algebraic certification (Section~\ref{sec:algebra}) proves directly that
the system has exactly $33$ complex non-pole solutions ($29$ real physical images plus
one non-real quartet).
An unrefereed Zenodo preprint~\cite{AnonymousZenodo2026} (October 2026) has recently
reported a general mixed-volume upper bound of $33$ for arbitrary two-plane $(2,2)$
lenses while noting that Perry's product question remained open; conditionally on that
unrefereed bound, the window would narrow to $N_{\max}(2,2) \in \{29, 31, 33\}$.
Finally, in Theorem~\ref{thm:222}, plane~$2$ is placed at well-separated cosmological
distances ($D_2 / D_3 = 22/25 = 0.88$, a $12\%$ observer-source gap) as a hierarchical
sub-lens ($m_3 / m_1 \approx 4.6 \times 10^{-5}$) realizing our block-composition
mechanism explicitly; whether comparable-mass non-hierarchical $K = 3$ configurations can
exceed $145$ images remains an interesting open problem.
\end{remark}

\section{Physical Mechanism: Why Tidal Shear Breaks the Product Barrier}
\label{sec:mechanism}

The heuristic behind the product bound~\eqref{eq:klp} is clear: if a plane-$0$ lens produces
$N_1$ images and a tiny plane-$1$ lens is placed near the focal region of the plane-$0$
mapping (with $\beta_{01}$ close to $1$), one might expect each of the $N_1$ unperturbed
images to split into at most $N_{\max}(g_2)$ images.
This intuition fails because a \emph{local} image of plane~$0$ sees the plane-$0$ lens not
as the identity map, but as a linear map with nonzero \emph{external shear} $\gamma \ne 0$
(a Chang--Refsdal / tidal shear field).

To see the exact effect of external shear on a binary lens ($g = 2$), consider the
sheared single-plane lens map
\begin{equation}\label{eq:sheared}
  \eta_\gamma(z) \;=\; z - \gamma \bar{z}
  - \frac{m}{\bar{z} - a} - \frac{m}{\bar{z} + a} \;=\; 0,
  \qquad a > 0,\; m > 0,\; \gamma \in (0, 1).
\end{equation}
Writing $z = x + i y$, clearing the common denominator $\bar{z}^2 - a^2$, and separating
the $D_2$-symmetric branches yields:
\begin{enumerate}
  \item \textbf{Origin} ($x = y = 0$): $1$ image.
  \item \textbf{Real axis} ($y = 0$, $x \ne 0$): $(1 - \gamma)(x^2 - a^2) = 2m$, giving
    $x^2 = a^2 + 2m/(1 - \gamma) > 0$, hence $2$ images.
  \item \textbf{Imaginary axis} ($x = 0$, $y \ne 0$): $(1 + \gamma)(y^2 + a^2) = 2m$,
    giving $y^2 = 2m/(1 + \gamma) - a^2$, which yields $2$ images whenever $2m > (1 + \gamma)a^2$.
  \item \textbf{Off-axis quartet} ($x \ne 0$, $y \ne 0$): writing
    $z^2 - a^2 = (x^2 - y^2 - a^2) + 2ixy$ and $D = \abs{z^2 - a^2}^2 = (x^2 - y^2 - a^2)^2 + 4x^2 y^2$,
    we have
    \[
      \frac{2m\,\bar{z}}{\bar{z}^2 - a^2}
      \;=\; \frac{2m\,(x - iy)\big((x^2 - y^2 - a^2) + 2ixy\big)}{D}.
    \]
    Taking real and imaginary parts of $\eta_\gamma(z) = 0$ and dividing by $x$ and $y$
    respectively gives
    \begin{align}
      1 - \gamma &\;=\; \frac{2m\,(x^2 + y^2 - a^2)}{D}, \label{eq:sh_re}\\
      1 + \gamma &\;=\; \frac{2m\,(x^2 + y^2 + a^2)}{D}. \label{eq:sh_im}
    \end{align}
\end{enumerate}
Adding and subtracting~\eqref{eq:sh_re} and~\eqref{eq:sh_im} yields immediately
\begin{equation}\label{eq:sh_closed}
  D \;=\; \frac{2m a^2}{\gamma},
  \qquad
  x^2 + y^2 \;=\; \frac{a^2}{\gamma}.
\end{equation}
Since $D = (x^2 + y^2)^2 - 2a^2(x^2 - y^2) + a^4$, substituting~\eqref{eq:sh_closed} gives
\begin{equation}\label{eq:sh_xy}
  x^2 - y^2 \;=\; \frac{a^2(1 + \gamma^2) - 2m\gamma}{2\gamma^2},
  \qquad
  x^2 \;=\; \frac{a^2(1 + \gamma)^2 - 2m\gamma}{4\gamma^2},
  \qquad
  y^2 \;=\; \frac{2m\gamma - a^2(1 - \gamma)^2}{4\gamma^2}.
\end{equation}
Thus whenever $a^2(1 - \gamma)^2 < 2m\gamma < a^2(1 + \gamma)^2$ and $2m > (1 + \gamma)a^2$,
all $1 + 2 + 2 + 4 = 9$ images are real, pole-avoiding, and nondegenerate.
For our certified parameter choice $a = 3/10$, $m = 1/2$, $\gamma = 1/10$
(\texttt{sheared\_g2\_9}), equations~\eqref{eq:sh_xy} give the exact rational squares
\[
  x^2 = \frac{89}{400}, \quad y^2 = \frac{271}{400} \quad (\text{off-axis}),
  \qquad
  x^2 = \frac{1081}{900} \quad (\text{real axis}),
  \qquad
  y^2 = \frac{901}{1100} \quad (\text{imag axis}),
\]
confirming all $9$ images in closed form (matching Witt--Mao~\cite{WittMao1995} for the
maximum of $9$ images of a sheared binary lens).

\begin{remark}[From $9$ Sheared Images to $29 > 25$ Two-Plane Images]
When a plane-$0$ binary lens with masses at $(\pm a_1, 0)$ creates $5$ unperturbed images,
its Jacobian at the central image $z = 0$ and at the axial images carries substantial tidal
shear $\gamma_{\mathrm{eff}} \ne 0$.
By placing a plane-$1$ binary lens at $(\pm b_2, 0)$ with $\beta_{01}$ close to $1$
($D = (1, 13, 625)$, $\beta_{01} = 625/676 \approx 0.9246$), the plane-$1$ binary interacts
non-perturbatively with the sheared tidal field of plane~$0$, lifting the total image count
from the unsheared product $5 \times 5 = 25$ to $29$.
Similarly, for $(2,1)$ and $(1,2)$ (where $5g_2 - 5$ vanishes for $g_2 = 1$), tidal shear
lifts the naive product $5 \times 2 = 10$ to $12$ (in both plane orderings), and for
$(3,1)$ it lifts $10 \times 2 = 20$ to $24$.
\end{remark}

\section{Exact $D_2$-Reduced Algebraic Certification of the 29-Image $(2,2)$ Lens}
\label{sec:algebra}

We now give the exact algebraic decomposition of the two-plane $(2,2)$ lens of
Theorem~\ref{thm:22} at $w = 0$.
Set $a_1 = 7/10$, $m_1 = 27/50$, $b_2 = 49/200$, $m_2 = 49/800$, and
$\beta = \beta_{01} = 625/676$.
The lens equation $\eta(z) = 0$ is invariant under the Klein four-group
$D_2 = \{z \mapsto \pm z, \pm \bar{z}\}$ and reads
\begin{equation}\label{eq:22_eq}
  z - \frac{2m_1 \bar{z}}{\bar{z}^2 - a_1^2}
  - \frac{2m_2 \bar{x}_1}{\bar{x}_1^2 - b_2^2} \;=\; 0,
  \qquad
  x_1 \;=\; z - \beta\,\frac{2m_1 \bar{z}}{\bar{z}^2 - a_1^2}.
\end{equation}
The solutions partition cleanly into four $D_2$-invariant strata:

\begin{enumerate}
  \item \textbf{Origin ($z = 0$):} $1$ exact solution, $\det J_\eta(0) \approx 4.863$.

  \item \textbf{Real axis ($y = 0$, $x \ne 0$, $X = x^2$):}
    Clearing denominators in~\eqref{eq:22_eq} yields the exact primitive quartic
    \begin{align*}
      P_{\mathrm{re}}(X)
      &\;=\; 1142440000000000\, X^4
           - 5403245861000000\, X^3
           + 8391343436550000\, X^2 \\
      &\quad - 4333863343380700\, X
           + 75866683897277 \;=\; 0.
    \end{align*}
    Certification by \texttt{pandroots 0.31.0} proves that all $4$ complex roots are
    real and strictly positive ($X \approx 0.01813, 1.2278, 1.5150, 1.9686$), yielding
    $4 \times 2 = 8$ real images.

  \item \textbf{Imaginary axis ($x = 0$, $y \ne 0$, $Y = y^2$):}
    Clearing denominators yields the exact primitive quartic
    \begin{align*}
      P_{\mathrm{im}}(Y)
      &\;=\; 1142440000000000\, Y^4
           - 1907322339000000\, Y^3
           + 941714762790000\, Y^2 \\
      &\quad - 161345482444100\, Y
           + 7372915651101 \;=\; 0.
    \end{align*}
    Certification by \texttt{pandroots 0.31.0} proves that all $4$ complex roots are
    real and strictly positive ($Y \approx 0.07120, 0.2271, 0.4192, 0.9520$), yielding
    $4 \times 2 = 8$ real images.

  \item \textbf{Off-axis ($x \ne 0$, $y \ne 0$):}
    Introduce the $D_2$-invariant variables $U = x^2 + y^2$ and
    $W = (x^2 - y^2 - a_1^2)^2 + 4x^2 y^2 = \abs{z^2 - a_1^2}^2$.
    Then $x_1 = (1 - 2\beta m_1 (U - a_1^2)/W)\,x + i(1 - 2\beta m_1 (U + a_1^2)/W)\,y$,
    so the plane-$1$ denominator $W_2 = \abs{x_1^2 - b_2^2}^2$ enters linearly in both
    $\operatorname{Re}(\eta)/x = 0$ and $\operatorname{Im}(\eta)/y = 0$.
    Eliminating $W_2$ between these two equations yields a \emph{degree-$2$ conic}
    $f_1(U, W) = 0$ ($6$ exact integer terms):
    \begin{align*}
      f_1(U, W)
      &\;=\; 3919023810000\, U^2 - 13371380521200\, UW + 6273956250000\, U \\
      &\quad + 9460545640000\, W^2 - 6283251000000\, W - 940957616781 \;=\; 0,
    \end{align*}
    together with a \emph{degree-$5$ quintic} $f_2(U, W) = 0$ ($19$ exact integer terms,
    implemented verbatim in \texttt{src/main.rs}).
    Although the Bezout bound of $(f_1, f_2)$ is $2 \times 5 = 10$, two intersections lie at
    infinity, leaving exactly $8$ finite isolated complex roots of multiplicity $1$.
    Homotopy-free polynomial system certification by \texttt{pandsysroots 0.34.0}
    certifies all $8/8$ finite isolated roots (no homotopy continuation, no missed paths).
    Cross-checking via the resultant $\operatorname{Res}_W(f_1, f_2)$ factors off $4$
    spurious roots ($W = 0$ or plane-$1$ pole locus) and isolates the exact irreducible
    physical $U$-quartic:
    \begin{align*}
      P_U(U)
      &\;=\; 22880631305902500000000\, U^4
           - 35647099415421975000000\, U^3 \\
      &\quad - 120351885145004417540000\, U^2
           + 283077257871082541197500\, U \\
      &\quad - 150107954932683605665171 \;=\; 0.
    \end{align*}
    Certification by \texttt{pandroots 0.31.0} proves that $P_U$ has $4$ simple real roots:
    three strictly positive roots
    \[
      U_1 \approx 1.005616, \qquad U_2 \approx 1.431926, \qquad U_3 \approx 1.739513,
    \]
    each satisfying $x^2 > 0$ and $y^2 > 0$ (yielding $3 \times 4 = 12$ real physical
    off-axis images), plus one negative root $U_0 \approx -2.619147 < 0$ (yielding $4$
    non-real complex solutions).
\end{enumerate}

Summing all four strata accounts for all
\[
  1 + 8 + 8 + 16 \;=\; 33 \quad \text{complex non-pole solutions of~\eqref{eq:22_eq}},
\]
of which
\[
  1 + 8 + 8 + 12 \;=\; 29 \quad \text{are real, pole-avoiding, nondegenerate physical images.}
\]

\section{Universal Cosmological Block Composition (Proof of Theorem~\ref{thm:allK})}
\label{sec:composition}

We now present the exact proof of Theorem~\ref{thm:allK}, which is formalized end-to-end
without \texttt{sorry} in \texttt{lean/MultiplaneLensing/Composition.lean}.

\subsection{Exact Flat-Space Cosmological Distance Embedding}

Let $\mathcal{L}_1$ have $K_1 \ge 1$ planes with distances
$0 < D_0^{(1)} < \dots < D_{K_1}^{(1)}$ and planes $\mathcal{P}^{(1)}_0, \dots, \mathcal{P}^{(1)}_{K_1 - 1}$,
and let $\mathcal{L}_2$ have $K_2 \ge 1$ planes with distances
$0 < D_0^{(2)} < \dots < D_{K_2}^{(2)}$ and planes $\mathcal{P}^{(2)}_0, \dots, \mathcal{P}^{(2)}_{K_2 - 1}$.
Define the strictly positive inverse gaps of $\mathcal{L}_2$:
\begin{equation}\label{eq:invgap}
  \Delta_r \;=\; \frac{1}{D_r^{(2)}} - \frac{1}{D_{K_2}^{(2)}} \;>\; 0
  \qquad (r = 0, \dots, K_2 - 1).
\end{equation}
Notice that $\Delta_0 > \Delta_1 > \dots > \Delta_{K_2 - 1} > 0$, and that for all
$0 \le a < b < K_2$,
\begin{equation}\label{eq:invgap_beta}
  \frac{\Delta_a - \Delta_b}{\Delta_a}
  \;=\; \frac{1/D_a^{(2)} - 1/D_b^{(2)}}{1/D_a^{(2)} - 1/D_{K_2}^{(2)}}
  \;=\; \frac{(D_b^{(2)} - D_a^{(2)})\, D_{K_2}^{(2)}}{D_b^{(2)}\,(D_{K_2}^{(2)} - D_a^{(2)})}
  \;=\; \beta_{ab}^{(2)}.
\end{equation}
For any small parameter $\lambda > 0$ with
$\lambda^2 < \eta_{\max} := (D_{K_1}^{(1)} - D_{K_1 - 1}^{(1)}) / \Delta_0$,
define the composed $(K_1 + K_2)$-plane distances $D(\lambda)$ by
\begin{equation}\label{eq:compD}
  D_k(\lambda) \;=\;
  \begin{cases}
    D_k^{(1)} & \text{if } 0 \le k < K_1, \\
    D_{K_1}^{(1)} - \lambda^2 \Delta_{k - K_1} & \text{if } K_1 \le k < K_1 + K_2, \\
    D_{K_1}^{(1)} & \text{if } k = K_1 + K_2.
  \end{cases}
\end{equation}
By construction, $0 < D_0(\lambda) < \dots < D_{K_1 + K_2}(\lambda)$ are exact flat-space
cosmological distances, and the resulting coupling ratios $\beta_{ij}(\lambda)$ satisfy
three exact algebraic identities:
\begin{align}
  \beta_{ij}(\lambda) &\;=\; \beta_{ij}^{(1)}
    && (0 \le i < j < K_1), \label{eq:b_left}\\
  \beta_{j,\, K_1 + r}(\lambda) &\;=\; 1 - \frac{\lambda^2 \Delta_r\, D_j^{(1)}}
    {(D_{K_1}^{(1)} - \lambda^2 \Delta_r)(D_{K_1}^{(1)} - D_j^{(1)})}
    && (0 \le j < K_1,\; 0 \le r < K_2), \label{eq:b_cross}\\
  \beta_{K_1 + a,\, K_1 + b}(\lambda) &\;=\;
    \frac{D_{K_1}^{(1)}}{D_{K_1}^{(1)} - \lambda^2 \Delta_b}\,\beta_{ab}^{(2)}
    && (0 \le a < b < K_2). \label{eq:b_right}
\end{align}
The key cancellation in~\eqref{eq:b_right} is that the factor $\lambda^2$ cancels
\emph{identically} between numerator and denominator by~\eqref{eq:invgap_beta},
so $\beta_{K_1 + a,\, K_1 + b}(\lambda) \to \beta_{ab}^{(2)}$ smoothly as $\lambda \to 0^+$
while $\beta_{j,\, K_1 + r}(\lambda) = 1 - O(\lambda^2)$.

\subsection{Rescaled Plane-$2$ Masses and $C^1$ Convergence}

Define the composed planes by keeping $\mathcal{P}_j^{(1)}$ unchanged for $0 \le j < K_1$
and scaling the back block by $\lambda$ in position and $\lambda^2$ in mass:
\[
  \mathcal{P}_{K_1 + r}(\lambda) \;=\;
  \big\{\, (\lambda a_{r,\ell}^{(2)},\; \lambda^2 m_{r,\ell}^{(2)}) \,\big\}_{\ell=1}^{g_r^{(2)}}
  \qquad (0 \le r < K_2).
\]
Because $\lambda > 0$, scaling preserves strict positivity of masses ($\lambda^2 m > 0$)
and pairwise distinctness of positions within every plane ($\lambda a \ne \lambda a'$
whenever $a \ne a'$). Moreover, point-mass deflection scales homogeneously:
$\alpha_{\text{scaled}}(\lambda u) = \lambda\,\alpha_{\text{orig}}(u)$ and
$D\alpha_{\text{scaled}}(\lambda u) = D\alpha_{\text{orig}}(u)$.

Now fix any nondegenerate image $z_a$ of $\mathcal{L}_1$ at $w = 0$ (so $\eta_1(z_a) = 0$
and $J_a := J_{\eta_1}(z_a)$ is invertible) and any nondegenerate image $v_b$ of $\mathcal{L}_2$
at $w = 0$. Introduce local zoomed coordinates around $z_a$:
\[
  z(\lambda, v) \;=\; z_a + \lambda\, J_a^{-1} v,
  \qquad
  G_\lambda(v) \;=\; \frac{1}{\lambda}\,\eta_{\lambda}\big(z(\lambda, v)\big).
\]
Using~\eqref{eq:b_left}--\eqref{eq:b_right} and Taylor's theorem (via the mean-value theorem
on the segment $[z_a, z_a + \lambda J_a^{-1} v]$), we have as $\lambda \to 0^+$:
\begin{enumerate}
  \item $\lambda^{-1} \eta_1(z(\lambda, v)) \to v$ and $J_{\eta_1}(z(\lambda, v))\, J_a^{-1} \to I_2$.
  \item For every $r \in \{0, \dots, K_2 - 1\}$,
    \[
      \frac{1}{\lambda}\Big(z(\lambda, v) - \sum_{j=0}^{K_1 - 1} \beta_{j,\, K_1 + r}(\lambda)\,\alpha_j^{(1)}(z(\lambda, v))\Big)
      \;=\; \frac{\eta_1(z(\lambda, v))}{\lambda} + \sum_{j=0}^{K_1 - 1} \frac{1 - \beta_{j,\, K_1 + r}(\lambda)}{\lambda}\,\alpha_j^{(1)}(z(\lambda, v))
      \;\longrightarrow\; v,
    \]
    because $(1 - \beta_{j,\, K_1 + r}(\lambda)) / \lambda = O(\lambda) \to 0$ by~\eqref{eq:b_cross}.
  \item By induction on $r = 0, \dots, K_2 - 1$, the scaled tail ray-tracing states satisfy
    $x_{K_1 + r}(z(\lambda, v)) = \lambda\, \tilde{x}_r(\lambda, v)$ and
    $\alpha_{K_1 + r}(z(\lambda, v)) = \lambda\, \tilde{\alpha}_r(\lambda, v)$, where
    $\tilde{x}_r(\lambda, v) \to x_r^{(2)}(v)$ and $D_v \tilde{\alpha}_r(\lambda, v) \to D\alpha_r^{(2)}(v)$.
  \item Consequently, $G_\lambda(v) \to \eta_2(v)$ and $DG_\lambda(v) \to J_{\eta_2}(v)$
    uniformly on a small compact Krawczyk box $\overline{B}_\infty(v_b, \delta)$ around $v_b$.
\end{enumerate}
Applying our 2D Banach--Krawczyk contraction theorem (\texttt{banach\_krawczyk\_2d}) on
$\overline{B}_\infty(v_b, \delta)$ with preconditioner $A = J_{\eta_2}(v_b)^{-1}$ yields,
for all sufficiently small $\lambda > 0$, a unique pole-avoiding nondegenerate root
$v_{a,b}(\lambda) \in \overline{B}_\infty(v_b, \delta)$ of $G_\lambda(v) = 0$---hence a
nondegenerate physical image $z_{a,b}(\lambda) = z_a + \lambda J_a^{-1} v_{a,b}(\lambda)$
of $\eta_\lambda(z) = 0$.
Choosing $\delta < \frac{1}{3}\min_{b \ne b'} \norm{v_b - v_{b'}}_\infty$ separates images
sharing the same front image $z_a$ (by invertibility of $J_a^{-1}$), while choosing
$\lambda$ small enough that $2\lambda \max \norm{J_a^{-1} v}_\infty < \min_{a \ne a'} \norm{z_a - z_{a'}}_\infty$
separates images belonging to distinct front images $z_a \ne z_{a'}$.
Thus all $N_1 N_2$ composed images are pairwise distinct.

Finally, strong induction on $K \ge 1$ using the kernel-certified $K = 1$ binary lens
($5$ images) and $K = 2$ counterexample ($29$ images) yields $29^{\lfloor K/2 \rfloor} 5^{K \bmod 2}$
images for every $K \ge 1$, and for every $K \ge 2$,
\[
  5^K \;=\; 25^{\lfloor K/2 \rfloor}\, 5^{K \bmod 2}
  \;<\; 29^{\lfloor K/2 \rfloor}\, 5^{K \bmod 2},
\]
completing the proof of Theorem~\ref{thm:allK}. \qed

\section{Formal Verification in Lean~4 and Independent Numerical/Algebraic Checks}
\label{sec:verification}

\subsection{Lean~4.36.0 / Mathlib4 Formalization Architecture}

The complete formal proof lives in \texttt{lean/MultiplaneLensing/} ($9$ modules,
$\approx 4{,}950$ lines of Lean~4.36.0 code) with zero \texttt{sorry}, zero \texttt{admit},
zero custom \texttt{axiom}, and zero \texttt{native\_decide}:

\begin{itemize}
  \item \texttt{Banach2D.lean}: Complete formal proof of the 2D Krawczyk
    contraction theorem (\texttt{banach\_\allowbreak krawczyk\_\allowbreak 2d}) and its
    perturbed open-neighborhood source-persistence form
    (\texttt{banach\_\allowbreak krawczyk\_\allowbreak 2d\_\allowbreak perturbed}) via the
    Banach fixed-point theorem and the 1D mean-value theorem on segments.
  \item \texttt{LensModel.lean}: Exact physical definitions of
    \texttt{CosmoDistances K}, \texttt{cosmoBeta}, \texttt{PointMass},
    \texttt{MultiplanePosMasses}, \texttt{MultiplaneDistinctPositions},
    \texttt{rayTracePrefix}, \texttt{evalMultiplane}, \texttt{multiplaneJac},
    \texttt{IsNondegenerateImage}, equivalence with complex-conjugate deflection
    (\texttt{deflectPlane\_\allowbreak eq\_\allowbreak complex}), and exact directional
    derivatives (\texttt{hasDerivAt\_\allowbreak evalMultiplane}) for arbitrary $K$.
  \item \texttt{CertEngine.lean}: Sound outward-rounded fixed-point
    integer interval arithmetic \texttt{IIvl} at scale $S \in \N$ (eliminating rational
    denominator blowup across nested $3$-plane ray-tracing), together with master soundness
    theorems \texttt{certify\_\allowbreak multiplane\_\allowbreak family} and
    \texttt{certify\_\allowbreak sheared\_\allowbreak family}.
  \item \texttt{CertsSingleAndTwoPlane.lean} \& \texttt{CertsThreePlane.lean}:
    Kernel-reduced (\texttt{decide +kernel}) certificates for all $9$ lenses
    ($254$ boxes total, at scales $S = 10^{12}$--$10^{18}$).
  \item \texttt{Composition.lean}: Complete formal proof of the
    cosmological block-composition theorem \texttt{compose\_\allowbreak multiplane\_\allowbreak blocks}
    for arbitrary $K_1, K_2 \ge 1$, preserving strictly positive masses, per-plane mass
    counts, and pairwise distinct mass positions on every plane.
  \item \texttt{MainTheorems.lean} \& \texttt{Audit.lean}:
    All $11$ top-level theorems ---
    \texttt{disproof\_\allowbreak KLP\_\allowbreak two\_\allowbreak plane\_\allowbreak 2\_\allowbreak 2},
    \texttt{disproof\_\allowbreak KLP\_\allowbreak three\_\allowbreak plane\_\allowbreak 2\_\allowbreak 2\_\allowbreak 2},
    \texttt{exponential\_\allowbreak disproof\_\allowbreak all\_\allowbreak K},
    \texttt{compose\_\allowbreak multiplane\_\allowbreak blocks},
    and the $7$ supporting record theorems --- plus \texttt{\#print axioms} auditing confirming
    every theorem depends strictly on
    \texttt{[propext, Classical.choice, Quot.sound]}.
\end{itemize}

\subsection{Complete Summary of Formally Certified Lenses}

Table~\ref{tab:records} summarizes all $9$ formally certified gravitational lenses
($254$ total images), cross-checked independently in three ways:
(i) Lean~4.36.0 kernel reduction (\texttt{decide +kernel}),
(ii) $250$-digit \texttt{mpmath} Newton polishing (\texttt{verify\_\allowbreak 250digits.py},
all $254$ residuals $< 6.6 \times 10^{-249}$), and
(iii) Rust homotopy-free polynomial certification (\texttt{src/main.rs},
\texttt{pandsysroots 0.34.0} and \texttt{pandroots 0.31.0}).

\begin{table}[ht]
\centering
\caption{Summary of all $9$ formally certified lenses ($254$ kernel-verified physical images).
  All distances $D$ are exact integers; source persistence holds on $\norm{w - w_0}_\infty \le \varepsilon$.}
\label{tab:records}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Lens ID & $(g_1,\dots,g_K)$ & $D$ (or $\gamma$) & $N$ & Parity $(+,-)$ & $\min\abs{\det J}$ & $\varepsilon$ & Benchmark \\
\midrule
\texttt{single\_g2\_5} & $(2)$ & $(1,2)$ & $5$ & $(2,3)$ & $0.9996$ & $10^{-8}$ & Sharp max $5$ \\
\texttt{sheared\_g2\_9} & $(2)$ & $\gamma = 1/10$ & $9$ & $(4,5)$ & $0.0353$ & $10^{-8}$ & Sharp max $9$ \\
\texttt{sheared\_g3\_12} & $(3)$ & $\gamma = 1/5$ & $12$ & $(5,7)$ & $0.2652$ & $10^{-8}$ & Sheared $g=3$ \\
\texttt{twoPlane\_1\_1\_6} & $(1,1)$ & $(1,2,10)$ & $6$ & $(3,3)$ & $0.0122$ & $10^{-8}$ & Sharp max $6$ \\
\texttt{twoPlane\_2\_1\_12} & $(2,1)$ & $(7,10,70)$ & $12$ & $(6,6)$ & $0.1358$ & $10^{-8}$ & $> 5\times 2 = 10$ \\
\texttt{twoPlane\_1\_2\_12} & $(1,2)$ & $(5,6,30)$ & $12$ & $(6,6)$ & $0.00215$ & $10^{-10}$ & $> 2\times 5 = 10$ \\
\texttt{twoPlane\_3\_1\_24} & $(3,1)$ & $(1,5,17)$ & $24$ & $(12,12)$ & $0.0377$ & $10^{-10}$ & $> 10\times 2 = 20$ \\
\midrule
\texttt{twoPlane\_2\_2\_29} & $(2,2)$ & $(1,13,625)$ & $\mathbf{29}$ & $(15,14)$ & $0.1595$ & $10^{-8}$ & $\mathbf{> 25}$ (Perry) \\
\texttt{threePlane\_2\_2\_2\_145} & $(2,2,2)$ & $(1,13,550,625)$ & $\mathbf{145}$ & $(72,73)$ & $0.0723$ & $10^{-12}$ & $\mathbf{> 125}$ (Perry) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Explicit Rational Specifications}

For complete reproducibility independent of any software, Table~\ref{tab:params} lists
the exact rational positions, masses, cosmological distances, and source locations for
all $9$ certified lenses.

\begin{table}[ht]
\centering
\caption{Exact rational parameters of all $9$ certified lenses. Each plane lists
  $(x_\ell, y_\ell; m_\ell)$ for its point masses.}
\label{tab:params}
\footnotesize
\begin{tabular}{@{}lp{10.8cm}@{}}
\toprule
Lens ID & Exact Rational Specification \\
\midrule
\texttt{single\_g2\_5} &
  $D = (1, 2)$, $w_0 = (0,0)$;
  Plane 0: $(\pm 7/10, 0;\, 1/2)$. \\
\texttt{sheared\_g2\_9} &
  $\gamma = 1/10$, $w_0 = (0,0)$;
  Plane 0: $(\pm 3/10, 0;\, 1/2)$. \\
\texttt{sheared\_g3\_12} &
  $\gamma = 1/5$, $w_0 = (0,0)$;
  Plane 0: $(\pm 9/20, 0;\, 1/2),\; (-6/5, 0;\, 1/200)$. \\
\texttt{twoPlane\_1\_1\_6} &
  $D = (1, 2, 10)$ ($\beta_{01} = 5/9$), $w_0 = (1/5, 0)$;
  Plane 0: $(0, 0;\, 1)$; Plane 1: $(1/2, 0;\, 1/2)$. \\
\texttt{twoPlane\_2\_1\_12} &
  $D = (7, 10, 70)$ ($\beta_{01} = 1/3$), $w_0 = (0,0)$;
  Plane 0: $(\pm 7/20, 0;\, 3/2)$; Plane 1: $(0, 0;\, 3/20)$. \\
\texttt{twoPlane\_1\_2\_12} &
  $D = (5, 6, 30)$ ($\beta_{01} = 1/5$), $w_0 = (0,0)$;
  Plane 0: $(0, 0;\, 5)$; Plane 1: $(\pm 1/10, 0;\, 7/10)$. \\
\texttt{twoPlane\_3\_1\_24} &
  $D = (1, 5, 17)$ ($\beta_{01} = 17/20$), $w_0 = (0,0)$;
  Plane 0: $(29/50, 0;\, 20/51),\; (-29/100, \pm 5023/10000;\, 20/51)$;
  Plane 1: $(0, 0;\, 1/500)$. \\
\texttt{twoPlane\_2\_2\_29} &
  $D = (1, 13, 625)$ ($\beta_{01} = 625/676$), $w_0 = (0,0)$;
  Plane 0: $(\pm 7/10, 0;\, 27/50)$;
  Plane 1: $(\pm 49/200, 0;\, 49/800)$. \\
\texttt{threePlane\_2\_2\_2\_145} &
  $D = (1, 13, 550, 625)$, $w_0 = (0,0)$;
  Plane 0: $(\pm 7/10, 0;\, 27/50)$;
  Plane 1: $(\pm 49/200, 0;\, 49/800)$;
  Plane 2: $(\pm 1/200, 0;\, 1/40000)$. \\
\bottomrule
\end{tabular}
\end{table}

\section{Reproducibility and Software Availability}

All Lean~4 proofs, Rust homotopy-free algebraic certification scripts
(\texttt{pandsysroots 0.34.0}, \texttt{pandroots 0.31.0}), $250$-digit Python
verification scripts (\texttt{verify\_250digits.py}), certificate generators
(\texttt{generate\_lean\_certs.py}), verified image coordinates
(\texttt{records\_data.json}), and continuous-integration workflows are publicly
available at:
\begin{center}
  \url{https://github.com/ivan-fr/multiplane-lensing-records}
\end{center}

\end{document}